\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[hmargin=22mm,vmargin=22mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[section]{placeins}
\usepackage{needspace}
\usepackage{microtype}
\usepackage[mathlines]{lineno}
\usepackage[numbers,sort]{natbib}

\usepackage[hidelinks,unicode]{hyperref}
\usepackage[capitalise,noabbrev,nameinlink]{cleveref}
\hypersetup{pdftitle={Recognizing split graphs of mim-width 1 is NP-complete},pdfauthor={Yota Otachi, Yuma Tamura}}
\DeclareMathOperator{\mimw}{mimw}
\DeclareMathOperator{\mim}{mim}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\newtheorem*{samenumbertheorem}{Theorem~\ref{\maintheoremlabel}}
\makeatletter
\NewDocumentEnvironment{maintheorem}{m +b}{%
  \def\maintheoremlabel{#1}%
  \begin{samenumbertheorem}#2\end{samenumbertheorem}%
  \if@filesw\immediate\write\@auxout{\string\savestatement{#1}{\unexpanded{#2}}}\fi
}{}
\newcommand{\savestatement}[2]{\expandafter\gdef\csname statement@#1\endcsname{#2}}
\newcommand{\introtheorem}[1]{%
  \begin{theorem}\label{#1}%
  \ifcsname statement@#1\endcsname
    \csname statement@#1\endcsname
  \else
    \textbf{??}\@latex@warning{Statement of `#1' undefined; run LaTeX again}%
  \fi
  \end{theorem}}
\makeatother

\AddToHook{env/lemma/before}{\Needspace{5\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace{5\baselineskip}}
\AddToHook{env/samenumbertheorem/before}{\Needspace{5\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace{4\baselineskip}}
\title{Recognizing split graphs of mim-width~$1$ is NP-complete}
\author{Yota Otachi\thanks{Department of Mathematical and Computing Science, School of Computing, Institute of Science Tokyo, Japan. \texttt{otachi@comp.isct.ac.jp}}
\and Yuma Tamura\thanks{Graduate School of Information Sciences, Tohoku University, Japan. \texttt{tamura@tohoku.ac.jp}}}
\date{}

\begin{document}
\maketitle
\vspace{-1.4\baselineskip}

\begin{abstract}
Mim-width is a graph parameter defined in terms of branch decompositions.
Many NP-hard problems can be solved in polynomial time on graphs given with a branch decomposition of bounded mim-width.
However, deciding whether a graph has mim-width at most~$w$ is known to be NP-hard for $w=1211$ [Bergougnoux, Bonnet, and Duron, ICALP~2025] and for $w=2$ [Dupr\'e la Tour, Lafond, and Ndiaye, ICALP~2026].
Vatshelle [Ph.D.\ thesis, 2012] asked whether graphs of mim-width~$1$ can be recognized in polynomial time, and several later papers restated this question.
We prove that deciding whether a graph has mim-width at most~$1$ is NP-complete, even for split graphs.
\end{abstract}
\vspace{-0.75\baselineskip}

\section{Introduction}
\enlargethispage{0.8\baselineskip}

Many graph algorithms decompose the input graph into parts, compute partial solutions on the parts, and combine them into a solution for the whole graph.
One of the best-known examples is dynamic programming on graphs of bounded \emph{treewidth}.
Courcelle's theorem~\cite{Courcelle1990IC,ArnborgLS1991JAlgorithms} applies to any fixed graph property $\Pi$ expressible in the monadic second-order logic $\mathrm{MSO}_2$, which allows quantification over vertices, edges, sets of vertices, and sets of edges.
Given an $n$-vertex graph and a tree decomposition of width at most $w$ with $O(n)$ nodes, we can test $\Pi$ in time $f(w)\,n$, where $f$ is some computable function.

When only the graph is given, we must first find a suitable tree decomposition.
Bodlaender~\cite{Bodlaender1996SICOMP} gave a linear-time algorithm that, for every fixed $w$, decides whether a given graph has treewidth at most $w$ and, if so, constructs a tree decomposition of width at most $w$.
Combining these results, we can test the property $\Pi$ in linear time on graphs of bounded treewidth even if a tree decomposition is not provided.

A similar approach can be used for some graph classes of unbounded treewidth.
For example, for graphs of bounded \emph{rank-width}, Hlin\v{e}n\'y and Oum~\cite{HlinenyO2008SICOMP} gave a cubic-time algorithm that finds a rank decomposition of bounded width.
Using this decomposition, we can test in polynomial time any fixed graph property expressible in $\mathrm{MSO}_1$, the restriction of $\mathrm{MSO}_2$ in which we quantify only over vertices and sets of vertices~\cite{CourcelleMR2000TOCS,OumS2006JCTB}.

In this paper, we study \emph{maximum induced matching width}, or \emph{mim-width}, introduced by Vatshelle~\cite{Vatshelle2012Thesis}.
Rank-width and mim-width use the same kind of decomposition.
Let $G$ be a graph with at least two vertices.
A \emph{branch decomposition} $T$ of $G$ is a tree in which every internal vertex has degree~$3$ and whose leaves are in one-to-one correspondence with the vertices of $G$.
Each edge $e$ of $T$ yields a cut $(A,B)$ of $G$, where $A$ and $B$ correspond to the leaves of $T$ in the two components of $T-e$.
The two parameters differ in how they measure the edges crossing this cut.

Let $G[A,B]$ be the bipartite subgraph of $G$ formed by the edges between $A$ and $B$.
Rank-width assigns to the cut the rank over $\mathbb{F}_2$ of the adjacency matrix of $G[A,B]$ with rows $A$ and columns $B$.
Mim-width assigns to the cut the number of edges in a maximum \emph{induced matching} of $G[A,B]$; a matching is induced if its endpoints induce no other edges in $G[A,B]$.
In either case, the width of $T$ is the maximum of the values assigned to the cuts over all edges $e$ of $T$, and the width of $G$ is the minimum width over all branch decompositions of $G$.
We write $\mimw(G)$ for the mim-width of $G$.

Every class of bounded treewidth has bounded rank-width~\cite{Oum2008JGT}, and every class of bounded rank-width has bounded mim-width~\cite{Vatshelle2012Thesis}.
The converse is not true in either case.
Complete graphs have rank-width at most~$1$ but unbounded treewidth, and interval graphs have mim-width at most~$1$~\cite{BelmonteV2013TCS,JaffkeKST2019TCS} but unbounded rank-width~\cite{BelmonteV2013TCS}.
Thus, mim-width is strictly more general than rank-width, and hence algorithms based on mim-width can be applied to a wider range of graph classes.

Bergougnoux, Dreier, and Jaffke~\cite{BergougnouxDJ2023SODA} proved an analogue of Courcelle's theorem for mim-width.
Given an $n$-vertex graph and a branch decomposition of mim-width at most $w$, their algorithm solves every fixed problem expressible in distance neighborhood logic with acyclicity and connectivity constraints (\mbox{\textsf{A\&C DN}} logic) in time $n^{O(w)}$.
In this logic, we can ask for vertex sets that satisfy conditions on their sizes, on their neighborhoods up to a fixed distance, and on connectivity and acyclicity.
Examples include \textsc{Independent Set}, \textsc{Dominating Set}, \textsc{Feedback Vertex Set}, and \textsc{Longest Induced Path}.

For many graph classes, such as interval graphs, permutation graphs, circular-arc graphs, and convex graphs, we can construct a branch decomposition of bounded mim-width in polynomial time~\cite{BelmonteV2013TCS,JaffkeKST2019TCS}.
Therefore, on these classes, we can solve every fixed problem expressible in \mbox{\textsf{A\&C DN}} logic in polynomial time even if a branch decomposition is not given.

However, for general graphs, no polynomial-time algorithm for constructing such a tree was known.
Even the complexity of deciding whether a given graph has mim-width at most $w$, for fixed $w$, was open for many years~\cite{JaffkeKST2019TCS,BergougnouxDJ2023SODA,BergougnouxBD2025ICALP,SaetherV2016TCS}.
Bergougnoux, Bonnet, and Duron~\cite{BergougnouxBD2025ICALP} proved that the problem is NP-hard for $w=1211$.
Dupr\'e la Tour, Lafond, and Ndiaye~\cite{DupreLaTourLN2026ICALP} subsequently proved that it is NP-complete for $w=2$.
The case $w=1$ is of particular interest because graphs of mim-width at most~$1$ include many well-known graph classes, such as interval graphs, permutation graphs, and distance-hereditary graphs~\cite{OtachiST2024SWAT}.
In 2012, Vatshelle~\cite{Vatshelle2012Thesis} asked whether graphs of mim-width~$1$ can be recognized in polynomial time, and later papers restated this as an open problem~\cite{SaetherV2016TCS,JaffkeKST2019TCS,OtachiST2024SWAT,DupreLaTourLN2026ICALP}.
Recently, Dupr\'e la Tour et al. proved that two closely related problems are NP-complete: recognizing \emph{leaf powers}~\cite{DupreLaTourLN2026SODA}, which form a proper subclass of the graphs of mim-width at most~$1$~\cite{JaffkeKST2019TCS}, and deciding whether a graph has \emph{sim-width} at most~$1$~\cite{DupreLaTourLN2026ICALP}, where sim-width~\cite{KangKST2017TCS} is a variant of mim-width in which the matching must be induced in $G$ rather than in $G[A,B]$.
However, neither of these results directly implies NP-hardness for $w=1$, and the complexity of this case remained open.
In a recent preprint, Kadri~\cite{Kadri2026Zenodo} announced that the problem is NP-complete on general graphs for every fixed $w\ge 1$.

\subsection{Our contribution}

We prove that the problem for $w=1$ is NP-complete even for \emph{split graphs}, whose vertices can be partitioned into a clique and an independent set.

\introtheorem{thm:split}

We obtained \Cref{thm:split} independently of Kadri's work.
Kadri~\cite{Kadri2026Zenodo} asked whether the problem remains hard on chordal graphs.
Since every split graph is chordal, \Cref{thm:split} answers this question affirmatively.
\Cref{thm:split} contrasts with the situation for several other width parameters at threshold~$1$.
Graphs of treewidth at most~$1$ are precisely the forests, and graphs of rank-width at most~$1$ are precisely the distance-hereditary graphs~\cite{Oum2005JCTB}.
Both classes can be recognized in linear time; see~\cite{DamiandHP2001TCS} for distance-hereditary graphs.
For some other parameters, recognition is tractable for small thresholds but NP-complete for larger ones.
Graphs of \emph{twin-width} at most~$1$ can be recognized in linear time~\cite{AhnJKPRW2025STACS}, whereas deciding whether a graph has twin-width at most~$4$ is NP-complete~\cite{BergeBD2022ICALP}.
Graphs of \emph{tree-independence number} at most~$1$ are precisely the chordal graphs and can be recognized in linear time, whereas deciding whether this number is at most $k$ is NP-complete for every fixed $k\ge 4$~\cite{DallardFGKM2026TALG}.
For \emph{clique-width}, Szeider~\cite{Szeider2026Zenodo} announced polynomial-time recognition for every fixed threshold at most~$6$, and Kwon and Lee~\cite{KwonL2026Zenodo} announced NP-completeness for every fixed threshold at least~$7$.
For mim-width, \Cref{thm:split} shows that, unless $\mathrm{P}=\mathrm{NP}$, the graphs of width~$1$ have no structural characterization that can be tested in polynomial time, even among split graphs.

\subsection{Technical overview}

We outline the reduction that proves \Cref{thm:split}.
The reduction of Dupr\'e la Tour et al.~\cite{DupreLaTourLN2026ICALP} for $w=2$ cannot be directly applied to the case $w=1$.
They reduce from \textsc{Unrooted Quartet Consistency}, which asks whether there is a tree consistent with a given set of trees on four leaves, called \emph{quartets}.
For each quartet, their reduction constructs a gadget that contains an induced cycle of length~$6$.
Since a graph with an induced cycle of length at least~$5$ has mim-width at least~$2$~\cite{Vatshelle2012Thesis}, the constructed graph has mim-width at least~$2$ even for yes-instances.

Our reduction differs from theirs in two respects.
First, we construct a split graph.
Since split graphs contain no induced cycle of length at least~$4$, the above obstacle does not arise.
To characterize the branch decompositions of width at most~$1$, we represent the split graph by a $0$--$1$ matrix $M$ whose rows and columns correspond to the independent set and the clique, respectively.
Consider the $2\times 2$ submatrices of $M$ with exactly one $1$ in each row and each column, such as the identity matrix $I_2$.
We show that a branch decomposition $T$ of the split graph has width at most~$1$ if and only if no edge of $T$ yields a cut $(A,B)$ such that one of $A$ and $B$ contains the two rows of such a submatrix and the other contains its two columns.

Second, we reduce from \textsc{$3$-Colorability}.
Let $H$ be the input graph, and let $G$ be the split graph that we construct from $H$.
Deleting an internal vertex $z$ from a branch decomposition of $G$ leaves three components.
Our idea is to use these components as the three color classes of a $3$-coloring of $H$.
For this purpose, we introduce three symbols $a,b,c$, which correspond to the three colors.
For simplicity, suppose that each vertex of $H$ and each symbol corresponds to one leaf of the branch decomposition, although our actual construction is more involved.
We choose $z$ so that $a$, $b$, and $c$ belong to different components.
Suppose that two adjacent vertices $u$ and $v$ of $H$ belong to the same component~$C$.
Then two of the symbols, say $x$ and $y$, lie outside~$C$.
Hence the edge between $z$ and $C$ yields a cut $(A,B)$ such that $A$ contains $u$ and $v$, and $B$ contains $x$ and $y$.
We construct $G$ so that $\{ux,vy\}$ is an induced matching of $G[A,B]$, which implies that the branch decomposition has width at least~$2$.
(In our actual construction, we use multiple copies of each vertex and color symbol, since a single copy would not suffice for all three possible pairs of symbols outside $C$.)
Thus, in a branch decomposition of width at most~$1$, adjacent vertices of $H$ belong to different components, and we obtain a $3$-coloring of $H$ by assigning to each vertex the color of the symbol in its component.
Conversely, we construct $G$ so that every $3$-coloring of $H$ yields a branch decomposition of width at most~$1$ in which each vertex of $H$ belongs to the component containing the symbol of its color.
In this way, branch decompositions of $G$ of width at most~$1$ correspond to $3$-colorings of $H$.

\subsection{Related work}

\paragraph{Algorithms on graphs of bounded mim-width.}
Belmonte and Vatshelle~\cite{BelmonteV2013TCS} and Bui-Xuan, Telle, and Vatshelle~\cite{BuiXuanTV2013TCS} showed that locally checkable vertex subset and partitioning problems, such as \textsc{Independent Set} and \textsc{Dominating Set}, can be solved in time $n^{O(w)}$ on $n$-vertex graphs given with a branch decomposition of mim-width $w\ge 1$.
Fomin, Golovach, and Raymond~\cite{FominGR2020Algorithmica} proved that \textsc{Independent Set} and \textsc{Dominating Set} are W[1]-hard parameterized by $w$ even when such a decomposition is given, and Bakkane and Jaffke~\cite{BakkaneJ2022IPEC} extended this to many other locally checkable vertex subset problems.
On graphs given with such a decomposition, Gonzalez and Mann~\cite{GonzalezM2024DAM} gave $n^{O(w)}$-time algorithms for a more general class of locally checkable problems, including \textsc{$b$-Coloring} with a fixed number of colors.

Algorithms are also known for problems with connectivity, acyclicity, or distance constraints.
Jaffke, Kwon, and Telle gave algorithms for \textsc{Longest Induced Path} and \textsc{Induced Disjoint Paths}~\cite{JaffkeKT2020DAM} and for \textsc{Feedback Vertex Set}~\cite{JaffkeKT2020Algorithmica}.
Bergougnoux and Kant\'e~\cite{BergougnouxK2021SIDMA} gave algorithms for variants of locally checkable problems with connectivity or acyclicity constraints.
Jaffke et al.~\cite{JaffkeKST2019TCS} gave algorithms for distance variants of domination problems.
The meta-theorem for \mbox{\textsf{A\&C DN}} logic~\cite{BergougnouxDJ2023SODA} handles all these types of constraints.
Bergougnoux, Papadopoulos, and Telle~\cite{BergougnouxPT2022Algorithmica} gave algorithms with running time $n^{O(w^2)}$ for \textsc{Subset Feedback Vertex Set} and \textsc{Node Multiway Cut}, which are not covered by this meta-theorem.
All of these algorithms require a branch decomposition as part of the input.
In contrast, Bergougnoux, Korhonen, and Razgon~\cite{BergougnouxKR2023WG} obtained a quasipolynomial-time algorithm for \textsc{Independent Set} on graphs of bounded mim-width that does not require a decomposition.

Some problems remain NP-hard even on graphs of bounded mim-width.
Otachi, Suzuki, and Tamura~\cite{OtachiST2024SWAT} showed that \textsc{Clique} and \textsc{Induced Cluster Subgraph} can be solved in polynomial time given a branch decomposition of mim-width at most~$1$, but are NP-hard on graphs of mim-width at most~$2$.
Bergougnoux and Jaffke~\cite{BergougnouxJ2025IPEC} proved that \textsc{Hamiltonian Path} and \textsc{Hamiltonian Cycle} are NP-hard even when a branch decomposition of mim-width at most~$26$ is given.

\paragraph{Mim-width of graph classes.}
Interval graphs, permutation graphs, convex graphs~\cite{BelmonteV2013TCS}, and distance-hereditary graphs~\cite{OtachiST2024SWAT} have mim-width at most~$1$.
Circular-arc graphs, circular permutation graphs, and trapezoid graphs have mim-width at most~$2$, and $k$-polygon graphs have mim-width at most~$2k$ for every fixed $k$~\cite{BelmonteV2013TCS}.
For all of these classes, a branch decomposition whose mim-width is at most the stated bound can be constructed in polynomial time~\cite{BelmonteV2013TCS,OtachiST2024SWAT}.
Leaf powers also have mim-width at most~$1$~\cite{JaffkeKST2019TCS}, although recognizing them is NP-complete~\cite{DupreLaTourLN2026SODA}.
Moreover, a graph has mim-width at most~$1$ if and only if its complement does~\cite{Vatshelle2012Thesis}.
Brettell et al.~\cite{BrettellHMPP2022JGT} identified classes, each defined by two forbidden induced subgraphs, that have unbounded clique-width but bounded mim-width, and for which a branch decomposition of bounded mim-width can be constructed in polynomial time.
Bonnet and Chang~\cite{BonnetC2026arXiv} showed that graphs of twin-width at most~$2$ have mim-width at most~$8$.

In contrast, split graphs, for which we prove NP-completeness, have unbounded mim-width.
Kang et al.~\cite{KangKST2017TCS} constructed split graphs of mim-width $\Omega(\log n/\log\log n)$ on $n$ vertices, and Mengel~\cite{Mengel2018DAM} proved a linear lower bound even for strongly chordal split graphs.
Bipartite graphs also have unbounded mim-width; Brault-Baron, Capelli, and Mengel~\cite{BraultBaronCM2015STACS} constructed chordal bipartite graphs of mim-width linear in the number of vertices.

\paragraph{Computing mim-width.}
When $w$ is part of the input, deciding whether $\mimw(G)\le w$ is NP-hard and W[1]-hard parameterized by $w$~\cite{SaetherV2016TCS}.
Moreover, Bonnet~\cite{Bonnet2026arXiv} proved that mim-width cannot be approximated within any constant factor in polynomial time unless $\mathrm{P}=\mathrm{NP}$.
For fixed thresholds, Bergougnoux et al.~\cite{BergougnouxBD2025ICALP} proved that it is NP-hard to distinguish graphs of mim-width at most~$1211$ from those of mim-width at least~$1216$.
Wang~\cite{Wang2026Zenodo} announced that, for every fixed $w\ge 2$, it is NP-hard to distinguish graphs of mim-width at most $w$ from those of mim-width at least $2w$.
On the positive side, Eiben et al.~\cite{EibenGHJK2022ITCS} gave algorithms for computing an optimal branch decomposition that are fixed-parameter tractable when parameterized by treedepth or by the combination of treewidth and maximum degree.

\subsection{Future work}

\emph{Linear mim-width} is defined in the same way as mim-width, except that we consider only branch decompositions whose internal vertices form a path.
Dupr\'e la Tour et al.~\cite{DupreLaTourLN2026ICALP} proved that deciding whether a graph has linear mim-width at most~$2$ is also NP-complete, and Wang~\cite{Wang2026Zenodo} announced the same result for every fixed threshold at least~$2$.
However, it remains open whether graphs of linear mim-width at most~$1$ can be recognized in polynomial time~\cite{HogemoTV2019WG,DupreLaTourLN2026ICALP,Kadri2026Zenodo}.
Our reduction does not resolve this question.

\subsection*{Use of generative AI}
The ideas of the proofs in this paper were obtained using OpenAI Codex with the model GPT-6.3 Astra.
Claude Opus~5.6 (Anthropic) was used to write the first draft of the manuscript, to revise and proofread the text, and to prepare the figures.
It was also used to search for related work and to check the proofs.
The authors have verified all proofs and references and take full responsibility for the content of this paper.

\section{Preliminaries}\label{sec:prelim}

All graphs in this paper are finite, simple, and undirected.
For a graph $G$, we denote its vertex set by $V(G)$ and its edge set by $E(G)$.
The \emph{degree} of a vertex $v$ is the number of vertices adjacent to $v$.
A \emph{matching} is a set of edges no two of which share an endpoint.
A \emph{clique} is a set of pairwise adjacent vertices, and an \emph{independent set} is a set of pairwise non-adjacent vertices.
A graph is \emph{split} if its vertex set can be partitioned into a clique and an independent set.
For an integer $d\ge 1$, we write $[d]=\{1,\ldots,d\}$.

A \emph{cut} $(A,B)$ of $G$ is a partition of $V(G)$ into non-empty sets $A$ and $B$.
The \emph{bipartite subgraph} $G[A,B]$ of this cut has vertex set $V(G)$ and contains exactly the edges of $G$ with one endpoint in $A$ and the other in $B$.
A matching in $G[A,B]$ is \emph{induced} if its endpoints induce in $G[A,B]$ exactly the edges of the matching.
We denote by $\mim_G(A,B)$ the size of a maximum induced matching in $G[A,B]$.
For two sets $X,Y\subseteq V(G)$, the cut $(A,B)$ \emph{separates} $X$ from $Y$ if one of $A$ and $B$ contains $X$ and the other contains $Y$.

A \emph{leaf} of a tree is a vertex of degree at most~$1$, and every other vertex is \emph{internal}.
A \emph{full binary tree} is a rooted tree in which every vertex has either zero or exactly two children.
In particular, a single vertex is a full binary tree.
For $|V(G)|\ge 2$, a \emph{branch decomposition} of $G$ is a tree $T$ whose set of leaves is $V(G)$ and in which every internal vertex has degree~$3$.
For an internal vertex $z$ of $T$, the \emph{branches} at $z$ are the three components of $T-z$.
For an edge $e$ of $T$, let $A_e$ and $B_e$ be the sets of leaves of $T$ in the two components of $T-e$.
We call $(A_e,B_e)$ the cut \emph{induced} by $e$.
We say that $e$ separates $X$ from $Y$ if the cut induced by $e$ separates $X$ from $Y$.
The \emph{width} of $T$ and the \emph{mim-width} of $G$ are defined as follows:
\[
  \mimw_G(T)=\max_{e\in E(T)}\mim_G(A_e,B_e),
  \qquad \mimw(G)=\min_T\mimw_G(T),
\]
where the minimum is taken over all branch decompositions $T$ of $G$.

\Needspace{10\baselineskip}
\section{NP-completeness}\label{sec:split}

The main theorem of this paper is as follows.

\begin{maintheorem}{thm:split}
Deciding whether a graph has mim-width at most~$1$ is NP-complete, even for split graphs.
\end{maintheorem}

The problem is clearly in NP by using a branch decomposition of width at most~$1$ as a certificate.
For NP-hardness, we reduce from \textsc{$3$-Colorability}.
A \emph{$3$-coloring} of a graph assigns one of three colors to each vertex so that adjacent vertices receive different colors.
A graph is \emph{$3$-colorable} if it has a $3$-coloring.
The problem \textsc{$3$-Colorability} asks whether a given graph is $3$-colorable.
It is known that \textsc{$3$-Colorability} is NP-complete~\cite{GareyJS1976TCS}.

We first characterize split graphs of mim-width at most~$1$ by a condition on a matrix (\Cref{sec:split-matrix}).
We then construct such a matrix from an instance of \textsc{$3$-Colorability} (\Cref{sec:split-graph}) and prove that the reduction is correct (\Cref{sec:split-forward,sec:split-reverse}).

\subsection{A matrix characterization of width at most \texorpdfstring{$1$}{1}}\label{sec:split-matrix}

Every $0$--$1$ matrix $M$ defines a split graph $G_M$ in which the rows of $M$ form an independent set $I$, the columns of $M$ form a clique $K$, and a vertex in $I$ is adjacent to a vertex in $K$ if and only if the corresponding entry of $M$ is~$1$.
We identify the vertices in $I$ with the rows of $M$ and the vertices in $K$ with the columns of $M$.

For a set $X$ of rows and a set $Y$ of columns of $M$, we write $M[X,Y]$ for the submatrix of $M$ formed by the rows in $X$ and the columns in $Y$, preserving their original order.
For an integer $d\ge 1$, let $I_d$ and $J_d$ denote the $d\times d$ identity matrix and the $d\times d$ all-ones matrix, respectively.
There are exactly two $0$--$1$ matrices of size $2\times 2$ with exactly one $1$ in each row and each column, namely
\[
 I_2=\begin{pmatrix}1&0\\0&1\end{pmatrix},\qquad
 J_2-I_2=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]

The following lemma characterizes the branch decompositions of $G_M$ of width at most~$1$ in terms of $2\times 2$ submatrices of $M$.
This allows us to prove the correctness of the reduction by considering submatrices of $M$ instead of induced matchings in $G_M$.

\begin{lemma}\label{lem:split-cut}
Let $M$ be a $0$--$1$ matrix, and let $G_M$ be the split graph defined by $M$.
A branch decomposition $T$ of $G_M$ has width at most~$1$ if and only if no edge of $T$ separates a set $X$ of two rows from a set $Y$ of two columns with $M[X,Y]\in\{I_2,J_2-I_2\}$.
\end{lemma}
\begin{proof}
Suppose first that $T$ has width at most~$1$.
Assume for contradiction that some edge of $T$ separates a set $X=\{x_1,x_2\}$ of two rows from a set $Y=\{y_1,y_2\}$ of two columns with $M[X,Y]\in\{I_2,J_2-I_2\}$, and let $(A,B)$ be the cut induced by this edge.
Without loss of generality, we may assume that $M[X,Y]=I_2$.
Then $x_1y_1, x_2y_2 \in E(G_M)$, whereas $x_1y_2, x_2y_1 \notin E(G_M)$.
Therefore, $\{x_1y_1,x_2y_2\}$ is an induced matching in $G_M[A,B]$, contradicting the assumption that $T$ has width at most~$1$.

Conversely, suppose that no edge of $T$ separates such sets $X$ and $Y$.
Assume for contradiction that $T$ has width at least~$2$.
Then some edge $e$ of $T$ induces a cut $(A,B)$ with $\mim_{G_M}(A,B)\ge 2$.
Hence $G_M[A,B]$ has an induced matching consisting of two edges $a_1b_1$ and $a_2b_2$ with $a_1,a_2\in A$ and $b_1,b_2\in B$.
Since the matching is induced, neither $a_1b_2$ nor $a_2b_1$ is an edge of $G_M$.
As $K$ is a clique, at least one of $a_1$ and $b_2$ belongs to $I$; by symmetry, we may assume that $a_1\in I$.
Since $I$ is an independent set and $a_1b_1\in E(G_M)$, we have $b_1\in K$.
Since $K$ is a clique and $a_2b_1\notin E(G_M)$, we have $a_2\in I$, and hence $b_2\in K$.
Thus, $e$ separates the set $X=\{a_1,a_2\}$ of two rows from the set $Y=\{b_1,b_2\}$ of two columns.
The matrix $M[X,Y]$ has exactly one $1$ in each row and each column, and therefore $M[X,Y]\in\{I_2,J_2-I_2\}$, a contradiction.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Constructing the matrix}\label{sec:split-graph}

Let $H$ be the input graph of \textsc{$3$-Colorability}.
We may assume that $H$ has at least one edge; otherwise, $H$ is trivially $3$-colorable.
Let $n=|V(H)|$ and $m=|E(H)|$.
From $H$, we will construct a $0$--$1$ matrix $M$ such that $G_M$ has mim-width at most~$1$ if and only if $H$ is $3$-colorable.

The idea behind the construction is as follows.
Let $T$ be a branch decomposition of $G_M$ of width at most~$1$.
We regard the three branches at a suitable internal vertex $z$ of $T$ as three colors.
For each vertex $u$ of $H$, we add four columns to $M$ and give $u$ the color of a branch that contains at least two of them.
For each edge $uv$ of $H$, the matrix $M$ has blocks that contain rows for $u$ and $v$.
If $u$ and $v$ had the same color, then one of these blocks would give a submatrix $I_2$ whose rows lie inside the branch and whose columns lie outside it, contradicting \Cref{lem:split-cut}.

We use the vertices of $H$ as \emph{row labels} and three symbols $a,b,c$, which correspond to the three colors, as \emph{column labels}. We refer to both as \emph{labels}.

\Needspace{11\baselineskip}
\paragraph{Construction of $M$.}
For distinct column labels $x,y\in\{a,b,c\}$, we write $xy$ for the set $\{x,y\}$.
We number the pairs in $E(H)\times\{ab,ac,bc\}$ from $1$ to $3m$.
For the $i$-th pair $(uv,xy)$, we define a matrix $S_i$ as follows.
Let $R_{u,i}$ and $R_{v,i}$ be disjoint sets of four rows, and let $C_{x,i}$ and $C_{y,i}$ be disjoint sets of four columns.
Let $O_4$ be the $4\times 4$ zero matrix, and define the $8\times 8$ matrix $S_i$ by
\[
 S_i=\begin{array}{c|cc}
            & C_{x,i} & C_{y,i}\\ \hline
    R_{u,i} & J_4 & O_4\\
    R_{v,i} & O_4 & J_4
 \end{array}.
\]
\Needspace{5\baselineskip}
Place $S_1,\ldots,S_{3m}$ on the diagonal, fill all entries below the diagonal blocks with $1$'s, and fill all entries above them with $0$'s; see \Cref{fig:split-matrix} for an example.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.86cm,y=-.5cm,every node/.style={font=\small,inner sep=0pt}]
  \node at (0.5,-0.5) {$C_{a,1}$}; \node at (1.5,-0.5) {$C_{b,1}$}; \node at (2.5,-0.5) {$C_{a,2}$}; \node at (3.5,-0.5) {$C_{c,2}$}; \node at (4.5,-0.5) {$C_{b,3}$}; \node at (5.5,-0.5) {$C_{c,3}$}; \node at (6.5,-0.5) {$C_{a,4}$}; \node at (7.5,-0.5) {$C_{b,4}$}; \node at (8.5,-0.5) {$C_{a,5}$}; \node at (9.5,-0.5) {$C_{c,5}$}; \node at (10.5,-0.5) {$C_{b,6}$}; \node at (11.5,-0.5) {$C_{c,6}$}; \node at (12.5,-0.5) {$C_u$}; \node at (13.5,-0.5) {$C_v$}; \node at (14.5,-0.5) {$C_w$};
  \node at (-0.5,0.5) {$R_{u,1}$}; \node at (0.5,0.5) {$J_4$}; \node at (1.5,0.5) {$O_4$}; \node at (12.5,0.5) {$I_4$};
  \node at (-0.5,1.5) {$R_{v,1}$}; \node at (0.5,1.5) {$O_4$}; \node at (1.5,1.5) {$J_4$}; \node at (13.5,1.5) {$I_4$};
  \draw (0,0) rectangle (2,2);
  \node at (-0.5,2.5) {$R_{u,2}$}; \node at (2.5,2.5) {$J_4$}; \node at (3.5,2.5) {$O_4$}; \node at (12.5,2.5) {$I_4$};
  \node at (-0.5,3.5) {$R_{v,2}$}; \node at (2.5,3.5) {$O_4$}; \node at (3.5,3.5) {$J_4$}; \node at (13.5,3.5) {$I_4$};
  \draw (2,2) rectangle (4,4);
  \node at (-0.5,4.5) {$R_{u,3}$}; \node at (4.5,4.5) {$J_4$}; \node at (5.5,4.5) {$O_4$}; \node at (12.5,4.5) {$I_4$};
  \node at (-0.5,5.5) {$R_{v,3}$}; \node at (4.5,5.5) {$O_4$}; \node at (5.5,5.5) {$J_4$}; \node at (13.5,5.5) {$I_4$};
  \draw (4,4) rectangle (6,6);
  \node at (-0.5,6.5) {$R_{v,4}$}; \node at (6.5,6.5) {$J_4$}; \node at (7.5,6.5) {$O_4$}; \node at (13.5,6.5) {$I_4$};
  \node at (-0.5,7.5) {$R_{w,4}$}; \node at (6.5,7.5) {$O_4$}; \node at (7.5,7.5) {$J_4$}; \node at (14.5,7.5) {$I_4$};
  \draw (6,6) rectangle (8,8);
  \node at (-0.5,8.5) {$R_{v,5}$}; \node at (8.5,8.5) {$J_4$}; \node at (9.5,8.5) {$O_4$}; \node at (13.5,8.5) {$I_4$};
  \node at (-0.5,9.5) {$R_{w,5}$}; \node at (8.5,9.5) {$O_4$}; \node at (9.5,9.5) {$J_4$}; \node at (14.5,9.5) {$I_4$};
  \draw (8,8) rectangle (10,10);
  \node at (-0.5,10.5) {$R_{v,6}$}; \node at (10.5,10.5) {$J_4$}; \node at (11.5,10.5) {$O_4$}; \node at (13.5,10.5) {$I_4$};
  \node at (-0.5,11.5) {$R_{w,6}$}; \node at (10.5,11.5) {$O_4$}; \node at (11.5,11.5) {$J_4$}; \node at (14.5,11.5) {$I_4$};
  \draw (10,10) rectangle (12,12);
  \node at (-0.5,12.5) {$R_a$}; \node at (0.5,12.5) {$I_4$}; \node at (2.5,12.5) {$I_4$}; \node at (6.5,12.5) {$I_4$}; \node at (8.5,12.5) {$I_4$};
  \node at (-0.5,13.5) {$R_b$}; \node at (1.5,13.5) {$I_4$}; \node at (4.5,13.5) {$I_4$}; \node at (7.5,13.5) {$I_4$}; \node at (10.5,13.5) {$I_4$};
  \node at (-0.5,14.5) {$R_c$}; \node at (3.5,14.5) {$I_4$}; \node at (5.5,14.5) {$I_4$}; \node at (9.5,14.5) {$I_4$}; \node at (11.5,14.5) {$I_4$};
  \draw (-1,0)--(15,0) (0,-1)--(0,15) (-1,12)--(15,12) (12,-1)--(12,15);
  \node at (3,9) {\fontsize{40}{40}\selectfont $1$}; \node at (9,3) {\fontsize{40}{40}\selectfont $0$};
  \node[anchor=east] at (-1.1,7.5) {$M=$};
\end{tikzpicture}
\caption{The matrix $M$ for the graph $H$ with exactly two edges $uv$ and $vw$, where the pairs $(uv,ab)$, $(uv,ac)$, $(uv,bc)$, $(vw,ab)$, $(vw,ac)$, $(vw,bc)$ are numbered $1,\ldots,6$ in this order.
The blocks $S_1,\ldots,S_6$ lie on the diagonal.
The large $1$ and $0$ indicate that all entries in the corresponding regions are $1$ and $0$, respectively.
The rows in $R_a,R_b,R_c$ and the columns in $C_u,C_v,C_w$ are auxiliary.
The empty cells in the auxiliary rows and columns represent $O_4$.}
\label{fig:split-matrix}
\end{figure}

Next, for each $u\in V(H)$, we append a set $C_u$ of four columns.
For each $x\in\{a,b,c\}$, we append a set $R_x$ of four rows.
We call the appended rows and columns \emph{auxiliary}, and the rows and columns of the blocks $S_1,\ldots,S_{3m}$ \emph{main}.
We denote the resulting $(24m+12)\times(24m+4n)$ matrix by $M$.

For each $i\in\{1,\ldots,3m\}$, write the $i$-th pair as $(uv,xy)$ and set
\[
 M[R_{u,i},C_u]=M[R_{v,i},C_v]=I_4,\qquad
 M[R_x,C_{x,i}]=M[R_y,C_{y,i}]=I_4.
\]
Set all remaining entries in the auxiliary rows and columns to $0$ (see \Cref{fig:split-matrix}).
This completes the construction of $M$.
Clearly, $M$ can be constructed in polynomial time.

\paragraph{Rows and columns for a label.}
We now introduce some notation that we use in the correctness proof.
For $j\in[4]$, we write $u_i^{(j)}$ for the $j$-th row of $R_{u,i}$ and $x_i^{(j)}$ for the $j$-th column of $C_{x,i}$.
For $u\in V(H)$, $x\in\{a,b,c\}$, and $j\in[4]$, we write $p_u^{(j)}$ for the $j$-th column of $C_u$ and $r_x^{(j)}$ for the $j$-th row of $R_x$.
For $u\in V(H)$ and $j\in[4]$, let $R_u^{(j)}$ be the set consisting of the $j$-th row of each set $R_{u,i}$.
For $x\in\{a,b,c\}$ and $j\in[4]$, let $C_x^{(j)}$ be the set consisting of the $j$-th column of each set $C_{x,i}$.
By the choice of the entries in the auxiliary rows and columns, $R_u^{(j)}$ is exactly the set of rows with a $1$ in column $p_u^{(j)}$, and $C_x^{(j)}$ is exactly the set of columns with a $1$ in row $r_x^{(j)}$; see \Cref{fig:split-sets} for an example.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.42cm,y=-.42cm,every node/.style={font=\footnotesize,inner sep=0pt}]
  \node at (0.5,0.5) {$1$};
  \node at (1.5,1.5) {$1$};
  \node[draw,circle,minimum size=3.6mm] at (2.5,2.5) {$1$};
  \node at (3.5,3.5) {$1$};
  \node[anchor=east] at (-.4,2) {$R_{u,1}$}; \node[anchor=west] (u1) at (4.5,2.5) {$u_1^{(3)}$};
  \node at (0.5,4.5) {$1$};
  \node at (1.5,5.5) {$1$};
  \node[draw,circle,minimum size=3.6mm] at (2.5,6.5) {$1$};
  \node at (3.5,7.5) {$1$};
  \node[anchor=east] at (-.4,6) {$R_{u,2}$}; \node[anchor=west] (u2) at (4.5,6.5) {$u_2^{(3)}$};
  \node at (0.5,8.5) {$1$};
  \node at (1.5,9.5) {$1$};
  \node[draw,circle,minimum size=3.6mm] at (2.5,10.5) {$1$};
  \node at (3.5,11.5) {$1$};
  \node[anchor=east] at (-.4,10) {$R_{u,3}$}; \node[anchor=west] (u3) at (4.5,10.5) {$u_3^{(3)}$};
  \draw (0,0) rectangle (4,12) (0,4)--(4,4) (0,8)--(4,8);
  \node at (2,-0.8) {$C_u$};
  \draw (6.3,2)--(6.6,2)--(6.6,11)--(6.3,11); \node[anchor=west] at (7,6.5) {$R_u^{(3)}$};
  \begin{scope}[xshift=5.6cm,yshift=-1.4cm]
    \node at (0.5,0.5) {$1$}; \node at (4.5,0.5) {$1$}; \node at (8.5,0.5) {$1$}; \node at (12.5,0.5) {$1$};
    \node at (1.5,1.5) {$1$}; \node at (5.5,1.5) {$1$}; \node at (9.5,1.5) {$1$}; \node at (13.5,1.5) {$1$};
    \node[draw,circle,minimum size=3.6mm] at (2.5,2.5) {$1$}; \node[draw,circle,minimum size=3.6mm] at (6.5,2.5) {$1$}; \node[draw,circle,minimum size=3.6mm] at (10.5,2.5) {$1$}; \node[draw,circle,minimum size=3.6mm] at (14.5,2.5) {$1$};
    \node at (3.5,3.5) {$1$}; \node at (7.5,3.5) {$1$}; \node at (11.5,3.5) {$1$}; \node at (15.5,3.5) {$1$};
    \node at (2,-0.8) {$C_{a,1}$}; \node at (2.5,5.1) {$a_1^{(3)}$};
    \node at (6,-0.8) {$C_{a,2}$}; \node at (6.5,5.1) {$a_2^{(3)}$};
    \node at (10,-0.8) {$C_{a,4}$}; \node at (10.5,5.1) {$a_4^{(3)}$};
    \node at (14,-0.8) {$C_{a,5}$}; \node at (14.5,5.1) {$a_5^{(3)}$};
    \draw (0,0) rectangle (16,4) (4,0)--(4,4) (8,0)--(8,4) (12,0)--(12,4);
    \node[anchor=east] at (-.4,2) {$R_a$};
    \draw (2,6.1)--(2,6.4)--(15,6.4)--(15,6.1); \node at (8.5,7.4) {$C_a^{(3)}$};
  \end{scope}
\end{tikzpicture}
\caption{The sets $R_u^{(3)}$ and $C_a^{(3)}$ for the graph $H$ in \Cref{fig:split-matrix}.
The empty cells represent $0$.
Left: the submatrices $M[R_{u,i},C_u]$ for $i\in\{1,2,3\}$.
The circled entries are the $1$'s in column $p_u^{(3)}$, and the rows containing them form $R_u^{(3)}$.
Right: the submatrices $M[R_a,C_{a,i}]$ for $i\in\{1,2,4,5\}$.
The circled entries are the $1$'s in row $r_a^{(3)}$, and the columns containing them form $C_a^{(3)}$.}
\label{fig:split-sets}
\end{figure}

\paragraph{Submatrices of the main rows and columns.}
The following lemma determines where the submatrices $I_2$ and $J_2-I_2$ occur among the main rows and columns of $M$.
We use it in both directions of the correctness proof.

\begin{lemma}\label{lem:split-blocks}
Let $X$ be a set of two main rows of $M$, and let $Y$ be a set of two main columns of $M$.
Then $M[X,Y]\in\{I_2,J_2-I_2\}$ if and only if, for some $i\in\{1,\ldots,3m\}$ with $i$-th pair $(uv,xy)$, the set $X$ consists of one row from $R_{u,i}$ and one row from $R_{v,i}$, and the set $Y$ consists of one column from $C_{x,i}$ and one column from $C_{y,i}$.
\end{lemma}
\begin{proof}
The ``if'' direction follows from the definition of $S_i$.

For the ``only if'' direction, suppose that $M[X,Y]\in\{I_2,J_2-I_2\}$.
We first show that both rows in $X$ belong to the same block.
Assume for contradiction that $X=\{r,r'\}$, where $r$ belongs to $S_i$ and $r'$ belongs to $S_{i'}$ with $i<i'$.
Since the entries below the diagonal blocks are $1$ and the entries above them are $0$, every main column with a $1$ in row $r$ also has a $1$ in row $r'$, contradicting $M[X,Y]\in\{I_2,J_2-I_2\}$.
By the same argument, both columns in $Y$ belong to the same block.

Let $S_i$ be the block containing the rows in $X$, and let $S_{i'}$ be the block containing the columns in $Y$.
If $i\ne i'$, then all entries of $M[X,Y]$ are equal by the construction of $M$, a contradiction.
Hence $i=i'$.
Let $(uv,xy)$ be the $i$-th pair.
If both rows in $X$ belonged to $R_{u,i}$ or both belonged to $R_{v,i}$, then the two rows of $M[X,Y]$ would be identical, a contradiction.
Hence $X$ consists of one row from $R_{u,i}$ and one row from $R_{v,i}$.
By the same argument, $Y$ consists of one column from $C_{x,i}$ and one column from $C_{y,i}$.
\end{proof}

\subsection{Sufficiency of \texorpdfstring{$3$}{3}-colorability}\label{sec:split-forward}

We now construct a branch decomposition of $G_M$ of width at most~$1$ from a $3$-coloring of $H$.
In this branch decomposition, the three branches at some vertex $z$ correspond to the three colors.

\begin{lemma}\label{lem:split-forward}
If $H$ is $3$-colorable, then $\mimw(G_M)\le 1$.
\end{lemma}
\begin{proof}
Fix a $3$-coloring of $H$ with colors $a,b,c$.
For each $x\in\{a,b,c\}$, let $T_x$ be an arbitrary full binary tree whose leaves are the column label $x$ and the vertices of $H$ of color $x$.
Add a new vertex $z$ and make it adjacent to the roots of $T_a$, $T_b$, and $T_c$ (see \Cref{fig:split-branches}, left).

For $u\in V(H)$ and $j\in[4]$, let $F_u^{(j)}$ be an arbitrary full binary tree whose leaves are $p_u^{(j)}$ and the rows in $R_u^{(j)}$.
For $x\in\{a,b,c\}$ and $j\in[4]$, let $F_x^{(j)}$ be an arbitrary full binary tree whose leaves are $r_x^{(j)}$ and the columns in $C_x^{(j)}$.
Each row and each column of $M$ is a leaf of exactly one of these trees.
For each label $t$, we combine the four trees $F_t^{(1)},\ldots,F_t^{(4)}$ into one full binary tree by adding three new vertices, and replace the leaf $t$ by this tree (see \Cref{fig:split-branches}, right).
The resulting tree $T$ is a branch decomposition of $G_M$.
For $u\in V(H)$ of color $x$, all rows in the sets $R_{u,i}$ and all columns in the sets $C_{x,i}$ belong to the branch at $z$ that contains the root of $T_x$.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 lab/.style={draw,rounded corners=2pt,fill=white,minimum width=6mm,minimum height=6mm,inner sep=1pt}]
 \begin{scope}[xshift=-.45cm,yshift=.4cm]
   \draw[thick] (-2.2,.62)--(0,1.6)--(2.2,.62) (0,1.6)--(0,.62);
   \foreach \X/\x/\v/\f in {-2.2/a/v/0,0/b/w/0,2.2/c/u/10}{
     \draw[fill=black!5] (\X,.62)--({\X-1},-.35)--({\X+1},-.35)--cycle;
     \node at (\X,-.03) {$T_{\x}$};
     \draw ({\X-.68},-.35)--({\X-.68},-.6) ({\X+.68},-.35)--({\X+.68},-.6);
     \node[lab] at ({\X-.68},-.9) {$\x$};
     \node at (\X,-.9) {$\cdots$};
     \node[lab,fill=black!\f] (leaf-\x) at ({\X+.68},-.9) {$\v$};
     \node at (\X,-1.55) {color $\x$};
   }
   \fill (0,1.6) circle(1.9pt) node[above] {$z$};
 \end{scope}
 \begin{scope}[xshift=7.6cm]
   \draw[thick] (0,2.44)--(0,1.94)--(-2.54,1.15) (0,1.94)--(2.11,1.15)
    (-3.47,.28)--(-2.54,1.15)--(-1.61,.28)
    (.91,.28)--(2.11,1.15)--(3.37,.28)
    (-.39,-.54)--(.91,.28)--(2.21,-.54);
   \foreach \X/\Y in {0/1.94,-2.54/1.15,2.11/1.15,.91/.28,-.39/-.54}
     \fill (\X,\Y) circle(1.65pt);
   \foreach \X/\j in {-3.47/1,-1.61/2,3.37/4}{
     \draw[fill=black!5] (\X,.28)--({\X-.80},-.67)--({\X+.80},-.67)--cycle;
     \node[font=\footnotesize] at (\X,-.42) {$F_u^{(\j)}$};
   }
   \node[lab,minimum width=9mm,minimum height=9mm,font=\footnotesize] (extra) at (-1.04,-1.55) {$p_u^{(3)}$};
   \node[lab,minimum width=9mm,minimum height=9mm,font=\footnotesize] (row) at (.26,-1.55) {$u_i^{(3)}$};
   \draw[thick] (extra.north)--(-.39,-.54)--(row.north);
   \draw[fill=black!5] (2.21,-.54)--(1.41,-1.49)--(3.01,-1.49)--cycle;
   \node[font=\footnotesize] at (2.31,-1.8) {other rows in $R_u^{(3)}$};
   \node[anchor=west,font=\footnotesize] at (1.3,.30) {$F_u^{(3)}$};
   \node[anchor=west,font=\footnotesize] at (.22,2.29) {to parent};
   \draw[densely dotted,line width=.9pt,-{Stealth[length=2.4mm]}] (leaf-c.east) to[out=60,in=180] node[pos=.5,above left,font=\footnotesize] {replace} (-.12,1.94);
 \end{scope}
\end{tikzpicture}
\caption{The construction of $T$.
Left: the tree obtained by making $z$ adjacent to the roots of $T_a$, $T_b$, and $T_c$, where the leaves of $T_x$ are the column label $x$ and the vertices of $H$ of color $x$.
Right: the tree that replaces the leaf $u\in V(H)$, where $F_u^{(3)}$ is shown in more detail.}
\label{fig:split-branches}
\end{figure}

We show that $T$ has width at most~$1$.
Let $X=\{r,r'\}$ be a set of two rows and $Y=\{p,q\}$ a set of two columns with $M[X,Y]\in\{I_2,J_2-I_2\}$, and let $e$ be an edge of $T$.
By \Cref{lem:split-cut}, it suffices to show that $e$ does not separate $X$ from $Y$.
We distinguish two cases.

\textbf{Case 1.} All rows in $X$ and all columns in $Y$ are main.
By \Cref{lem:split-blocks}, we may assume that $r\in R_{u,i}$, $r'\in R_{v,i}$, $p\in C_{x,i}$, and $q\in C_{y,i}$ for some $i\in\{1,\ldots,3m\}$ with $i$-th pair $(uv,xy)$.
Since $uv$ is an edge of $H$, the vertices $u$ and $v$ have different colors, and hence $r$ and $r'$ belong to different branches at $z$.
Similarly, since $x\ne y$, the columns $p$ and $q$ belong to different branches at $z$.
One side of the cut induced by $e$ is contained in a single branch at $z$, and hence contains at most one of $r,r'\in X$ and at most one of $p,q\in Y$.
Therefore, $e$ does not separate $X$ from $Y$.

\textbf{Case 2.} $X$ contains an auxiliary row or $Y$ contains an auxiliary column.
We consider the case where $Y$ contains an auxiliary column; the other case is analogous.
We may assume that $p$ is an auxiliary column, say $p=p_u^{(j)}$ with $u\in V(H)$ and $j\in[4]$.
By the construction of $T$, the leaves of $F_u^{(j)}$ are the column $p$ and the rows with a $1$ in column $p$.
Since $M[X,Y]\in\{I_2,J_2-I_2\}$, exactly one of the two rows in $X$ has a $1$ in column $p$.
We may assume that this row is $r$.
Hence $r$ and $p$ are leaves of $F_u^{(j)}$, whereas $r'$ is not.
Since $p$ is the only column among the leaves, $q$ is not a leaf of $F_u^{(j)}$ either.
If $e$ is an edge of $F_u^{(j)}$, then $r'\in X$ and $q\in Y$ are on the same side of the cut induced by $e$, since neither of them is a leaf of $F_u^{(j)}$.
Otherwise, $r\in X$ and $p\in Y$ are on the same side, since both of them are leaves of $F_u^{(j)}$.
Therefore, $e$ does not separate $X$ from $Y$.
\end{proof}

\Needspace{12\baselineskip}
\subsection{Necessity of \texorpdfstring{$3$}{3}-colorability}\label{sec:split-reverse}

We now construct a $3$-coloring of $H$ from a branch decomposition $T$ of $G_M$ of width at most~$1$.
We will choose an internal vertex $z$ of $T$ and assign each vertex $u$ of $H$ to a branch at $z$ that contains at least two of the four columns in $C_u$.
By the following lemma, this branch contains $R_u^{(j)}$ for some $j\in[4]$.
We use these rows to show that adjacent vertices are assigned to different branches.

\begin{lemma}\label{lem:split-transfer}
Let $M$ be the matrix constructed from $H$, let $T$ be a branch decomposition of $G_M$ of width at most~$1$, and let $(A,B)$ be the cut induced by an edge of $T$.
\begin{enumerate}
 \item For every $u\in V(H)$, if $|A\cap C_u|\ge 2$, then $R_u^{(j)}\subseteq A$ for some $j\in[4]$.
 \item For every $x\in\{a,b,c\}$, if $|A\cap R_x|\ge 2$, then $C_x^{(j)}\subseteq A$ for some $j\in[4]$.
\end{enumerate}
\end{lemma}
\begin{proof}
We prove the first statement; the proof of the second is analogous.
Suppose that $|A\cap C_u|\ge 2$.
Without loss of generality, we may assume that $A$ contains $p_1=p_u^{(1)}$ and $p_2=p_u^{(2)}$.
Assume for contradiction that $R_u^{(j)}\not\subseteq A$ for every $j\in[4]$.
For each $h\in\{1,2\}$, since $R_u^{(h)}\not\subseteq A$, we can choose a row $r_h\in R_u^{(h)}$ that belongs to $B$.
Since each submatrix $M[R_{u,i},C_u]$ is $I_4$, the row $r_h$ has a $1$ in column $p_h$ and a $0$ in every other column of $C_u$.
Hence $M[\{r_1,r_2\},\{p_1,p_2\}]\in\{I_2,J_2-I_2\}$.
However, the cut $(A,B)$ separates $\{p_1,p_2\}\subseteq A$ from $\{r_1,r_2\}\subseteq B$, contradicting \Cref{lem:split-cut}.
\end{proof}

\begin{lemma}\label{lem:split-reverse}
If $\mimw(G_M)\le 1$, then $H$ is $3$-colorable.
\end{lemma}
\begin{proof}
Let $T$ be a branch decomposition of $G_M$ of width at most~$1$.
Let $e$ be an edge of $T$, and let $(A,B)$ be the cut induced by $e$.
For each $x\in\{a,b,c\}$, we have $|A\cap R_x|\ge 2$ or $|B\cap R_x|\ge 2$, since $|R_x|=4$.
By the pigeonhole principle, we may assume without loss of generality that $|A\cap R_x|\ge 2$ and $|A\cap R_y|\ge 2$ for two distinct labels $x,y\in\{a,b,c\}$.
We orient $e$ toward the component of $T-e$ that contains the leaves in $A$ (see \Cref{fig:split-arrows}, left).
Note that, if $B$ also has this property, we choose one of the two orientations arbitrarily.
Since $T$ is a tree, some vertex $z$ of $T$ has no outgoing edge.
The vertex $z$ cannot be a leaf; otherwise, the edge incident with $z$ would be oriented toward the component consisting only of $z$, whereas every edge is oriented toward a component containing at least four leaves of $T$.
Thus $z$ is an internal vertex, and all three edges incident with $z$ are oriented toward $z$ (see \Cref{fig:split-arrows}, right).
Hence, for every branch at $z$, there are two distinct labels $x,y\in\{a,b,c\}$ such that at least two rows in $R_x$ and at least two rows in $R_y$ lie outside the branch.

We now define a $3$-coloring of $H$ with colors $1,2,3$.
Let $T_1$, $T_2$, and $T_3$ be the three branches at $z$.
For each vertex $u$ of $H$, since $|C_u|=4$, some branch $T_h$ contains at least two columns in $C_u$.
We assign $u$ the color $h$; if there are two such branches, we choose one of them arbitrarily.

We show that this assignment is indeed a $3$-coloring of $H$.
Assume for contradiction that $H$ has an edge $uv$ such that $u$ and $v$ have the same color~$h$.
Let $(A,B)$ be the cut induced by the edge between $z$ and $T_h$, where $B$ consists of the rows and columns in $T_h$.
Since both $u$ and $v$ have color $h$, we have $|B\cap C_u|\ge 2$ and $|B\cap C_v|\ge 2$.
By the choice of $z$, there are two distinct labels $x,y\in\{a,b,c\}$ such that $|A\cap R_x|\ge 2$ and $|A\cap R_y|\ge 2$.
By \Cref{lem:split-transfer}, there are $j,j',k,k'\in[4]$ such that $R_u^{(j)}\cup R_v^{(j')}\subseteq B$ and $C_x^{(k)}\cup C_y^{(k')}\subseteq A$.
Let $(uv,xy)$ be the $i$-th pair, and let
\[
 X=\{u_i^{(j)},v_i^{(j')}\}\qquad\text{and}\qquad Y=\{x_i^{(k)},y_i^{(k')}\}.
\]
Then $M[X,Y]\in\{I_2,J_2-I_2\}$ by \Cref{lem:split-blocks}.
However, the cut $(A,B)$ separates $X\subseteq B$ from $Y\subseteq A$, contradicting \Cref{lem:split-cut}.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
  arrow/.style={line width=.9pt,-{Stealth[length=2.6mm]}},
  pack/.style={draw,rounded corners=2pt,inner sep=3pt,fill=black!5}]
  \draw[fill=black!3] (-2.98,-1.10) rectangle (-.95,1.10);
  \node at (-1.96,.80) {$B$};
  \draw[fill=black!3] (.95,-1.10) rectangle (3.78,1.10);
  \node at (2.37,.80) {$A$};
  \node[pack] at (2.37,.18) {two rows in $R_x$};
  \node[pack] at (2.37,-.62) {two rows in $R_y$};
  \draw[densely dashed,thick] (0,-1.32)--(0,1.32);
  \draw[arrow] (-.95,0)--(.95,0);
  \begin{scope}[xshift=8.1cm,yshift=-.04cm]
    \foreach \x/\y/\i in {-2.4/0/1,1.77/.94/2,1.77/-.94/3}{
      \node[pack,minimum width=1.35cm,minimum height=7.2mm] (b\i) at (\x,\y) {branch $\i$};
      \draw[arrow] (b\i)--({.12*\x},{.12*\y});
    }
    \fill (0,0) circle(1.8pt) node[above=2.5pt] {$z$};
    \draw[densely dashed,thick] (-1.12,-1.18)--(-1.12,1.18);
    \node at (-1.50,.98) {$B$};
    \node at (-.74,.98) {$A$};
    \node at (.00,-.93) {\shortstack{outside\\branch $1$}};
  \end{scope}
\end{tikzpicture}
\caption{The orientation of the edges of $T$ in the proof of \Cref{lem:split-reverse}.
The dashed lines indicate cuts $(A,B)$ induced by edges of $T$.
Left: an edge $e$ is oriented toward the component of $T-e$ that contains the leaves in $A$, where $A$ contains at least two rows in each of $R_x$ and $R_y$ for two distinct labels $x,y$.
Right: all three edges incident with $z$ are oriented toward $z$.
The cut shown is induced by the edge between $z$ and branch~$1$, and $A$ consists of the rows and columns outside branch~$1$.}
\label{fig:split-arrows}
\end{figure}

\Cref{thm:split} follows from \Cref{lem:split-forward,lem:split-reverse}.

\FloatBarrier
\bibliographystyle{abbrvurl}
\bibliography{references}
\end{document}